\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage{hyperref}
\title{A lower bound of 0.242480007101 for Moser's convex worm problem with reflections}
\author{wearewell124578}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We report a computer-assisted area bound for a planar convex body containing a congruent copy of every unit polygonal arc with at most 109 segments. Each arc may be reflected independently. We combine bounds on horizontal chord lengths with the actual width and lowest point of the body. Twelve new subdivision trees extend earlier placement exclusions. The accompanying research notes include the detailed estimates, source listings and computational records.
\end{abstract}
\section{Statement and dependencies}
Write $\alpha_k$ for the infimal area of a compact convex set containing a copy of each polygonal path of length at most one with at most $k$ segments. The isometry may depend on the path. Write $\alpha$ for the corresponding constant for all rectifiable paths. Scaling a shorter path about its initial point shows that testing length one suffices by convexity.

\paragraph{Computer-assisted theorem.}
With the placement and computational inputs specified below,
\[
\boxed{\quad 0.242480007101<\alpha_{109}\leq\alpha.\quad}
\]
This extends the threshold $0.242400007088$ of \cite{old}. For comparison, Keller \cite{keller} used four paths to obtain $0.239$. The separate problem with reflections forbidden has different admissible placements.

The full technical supplement is Note 55 (in Chinese), included with the source. References to chapters below are to its first part, Global55. We use the localization, interval exclusions and transfer estimates of Note 51, Chapters 1, 5 and 7, and the section and triangle bounds of Note 52, both included under \texttt{prior}. The argument depends on these earlier computer-assisted results. It does not assume that a prescribed candidate polygon lies inside the body.

\paragraph{Coordinates.}
Suppose a feasible body $K$ has area at most $0.242480007101$. We may use the localization at the larger budget $0.242500007101$. After placing a unit segment, an equilateral triangle of side $1/2$ and the two paths $U_0,Z_0$ of Chapter 1, only the positive branch remains. In coordinates with the long base of the trapezoid $U_0$ horizontal, its vertices are $(\pm u,0),(\pm w,2v)$, where
\[
2^{44}(u,w,v)=(3636070985601,2867526324953,2939270410236).
\]
Let $x_U$ be the projection of the displacement from the segment midpoint to the trapezoid center onto the oriented segment. Write $(\cos\beta,-\sin\beta)$ for its direction. The remaining domain is contained in
\[
((.071,.102)\cup(.106,.150))\times[0,.172].
\]
\section{Combining area estimates}
Put $y_0=2v$, $m=2w$. Let the minimum ordinate be $-\Delta$ and the vertical width be $B$. Define $g(l)$ as the greatest height above the minimum attained by a horizontal chord of length at least $l$. Convex combinations of corresponding chord endpoints show that $g$ is concave. In particular $g(0)=B$. Chapter 2 constructs a lower bound $f$ on $[0,.300]$ by taking the upper concave envelope of guaranteed heights on a mesh, rounding values down and interpolating. Concavity of $g$ justifies both interpolation steps.

Let $T$ denote twice the area of the lower polygon in Chapter 2 before inserting the lowest point. The right and left chains admit extensions of the short base by $e_R,e_L\ge0$ at height $y_0$, with adjacent vertex heights $y_R,y_L$. Joining the lowest point to the long base and adding the two extension triangles gives the lower contribution
\[
T+2u\Delta+(y_0-y_R)e_R+(y_0-y_L)e_L
\]
to twice the area. Either extension can be discarded. For $0\le p\le q\le .300$ put
\[
C_{pq}=pf(p)+2\int_p^q f(l)\,dl+(m-q)f(q)-(m+q)y_0.
\]
For each $l\le m+e_R+e_L$ the chord at level $y_0$ and a highest qualifying chord guarantee every intervening level. Integrating the resulting lower bound on section lengths gives at least
$\int_0^{m+e_R+e_L}(g(l)-y_0-\Delta)\,dl$
above $y_0$. Interpolate from $B$ to $f(p)$, use $f$ up to $q$, then interpolate to $y_0+\Delta$ at the extended length. Adding the lower contribution yields
\begin{align*}
2|K|\ge{}&T+C_{pq}+pB+(2u-m-q)\Delta\\
 &+(f(q)-\Delta-y_R)e_R+(f(q)-\Delta-y_L)e_L .
\end{align*}
Keeping the actual $\Delta$ permits a negative coefficient. To handle boxes crossing width thresholds, let $C_j$ be the integral constant for width class $j$, with lower endpoint bound $b_j$. For any $\mu\ge0$,
\[
C_{pq}+pB\ge \min_j(C_j+\mu b_j)+(p-\mu)B.
\]
Indeed the realized class is among those minimized over and $B\ge b_j$ in that class. The implementation omits the extensions in this last family of inequalities.

\section{Exclusion and coverage}
Chapters 3--5 incorporate high points, bottom markers and triangle support inequalities. Chapter 6 permits another test path at a node. For a feasible body each selected path has a placement, so the children must cover every admissible placement, including the allowed reflection choices. Different nodes need not select the same path. Chapter 7 specifies the affine relaxations, one-sided tolerances and binary64 error model. The computations use floating point with explicit margins. There is no independent second implementation checking every new leaf.

\begin{center}
\small
\begin{tabular}{@{}llllr@{}}
\toprule
Root & $x_U$ & $\beta$ & Minimum budget & Nodes\\
\midrule
 v7a1 & $[.071,.077]$ & $[0,.172]$ & 0.242480008 & 16,798,473 \\
 v7z0 & $[.077,.081]$ & $[0,.029]$ & 0.242480008 & 627,616 \\
 v7z1 & $[.077,.081]$ & $[.029,.086]$ & 0.242480008 & 1,625,658 \\
 v7z2 & $[.077,.081]$ & $[.086,.123]$ & 0.242480008 & 332,417 \\
 v7z3 & $[.077,.081]$ & $[.123,.134]$ & 0.242480008 & 1,328,172 \\
 v7z4 & $[.077,.081]$ & $[.134,.142]$ & 0.242480008 & 773,329 \\
 v7z5 & $[.077,.081]$ & $[.142,.172]$ & 0.242480008 & 669,549 \\
 v7a3 & $[.081,.084]$ & $[0,.172]$ & 0.242500008 & 7,460,641 \\
 v7a4 & $[.084,.087]$ & $[0,.172]$ & 0.242490008 & 12,393,064 \\
 v7a5 & $[.087,.090]$ & $[0,.172]$ & 0.242500008 & 7,775,177 \\
 v5b50 & $[.090,.102]$ & $[0,.172]$ & 0.242500008 & 14,936,548 \\
 v6c50 & $[.106,.150]$ & $[0,.172]$ & 0.242500008 & 9,421,041 \\
\bottomrule
\end{tabular}
\end{center}
The twelve runs report 74,141,685 nodes, 24,503,183 closed leaves and zero unresolved leaves. The six middle angle intervals tile $[0,.172]$ on $[.077,.081]$. All other rows use the full angle interval. The union covers the remaining domain including the indicated endpoints. Lowering a budget preserves earlier exclusions and the coverage of possible placements by earlier children. The smallest final budget exceeds the asserted threshold by $8.99\cdot10^{-10}$. Thus the exclusions in Chapter 8, subject to the specified numerical checks, contradict feasibility.

Finally, a minimizing sequence has uniformly positive minimum width from the equilateral triangle. The two triangles on opposite sides of a diameter give an area lower bound of half the diameter times the perpendicular width. Hence diameters are bounded. After translation, Blaschke selection yields a convergent subsequence. For each fixed path the placement condition is closed by compactness of the orthogonal group and boundedness of translations. Area continuity gives attainment, proving the strict inequality.

\section{Reproduction and scope}
Unpack the source and run \texttt{python3 anc/restore.py} in a fresh directory. This verifies the recorded file digests and reconstructs the UTF-8 listings in \texttt{Worm55}. The earlier archives are supplied as expanded directories without the redundant HTML rendering of Note 52. The complete 24-part manuscript is \texttt{MoserWorm\_55.md}. Part 1 contains the proof details. The remaining parts include results on affine diameters, circumscribed polygons and symmetry. The exclusion of nontrivial symmetry predates this note (Note 34). The improved reflection thresholds are separate from the global bound.

In \texttt{Worm55}, with Python 3.11 or later and assertions enabled, run
\begin{verbatim}
python3 -B Replay55.py
python3 -B Replay55.py --tree v5b50
python3 -B Replay55.py --run
\end{verbatim}
The first command checks tables, logs and coverage conditional on Note 51. It cannot certify individual leaves. The second rebuilds one root and the third rebuilds all twelve, requiring a JDK (25 recommended). The logs do not store every leaf. A fresh run must itself close all branches. See \texttt{README.md} for budget changes and further checks.


\begin{thebibliography}{9}
\bibitem{keller} E. Keller, \emph{Improved bounds for universal convex covers of unit arcs}, arXiv:2609.21968 (2026).
\bibitem{old} wearewell124578, \emph{A lower bound of 0.242400007088 for Moser's convex worm problem with reflections}, Hexagon 2612.12080v1 (2026).
\end{thebibliography}
\end{document}